\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,xcolor,fancyhdr,enumitem}
\usepackage{amssymb}
\usepackage{lmodern}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent]{hyperref}
\definecolor{ink}{HTML}{19334A}
\definecolor{accent}{HTML}{086C68}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=1.9em}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\bs}{\mathrm{BS}}

\newcommand{\eps}{\varepsilon}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\hypersetup{pdftitle={Polynomial permutation stability and testing in virtually polycyclic groups}}
\begin{document}
\thispagestyle{plain}
{\sffamily\small\color{accent} GROUP THEORY \quad / \quad 1 JANUARY 2027\par}
\vspace{12pt}
{\sffamily\bfseries\LARGE\color{ink}Polynomial permutation stability and testing\\[3pt] in virtually polycyclic groups\par}
\vspace{7pt}
{\sffamily requirebuzz\par}
\vspace{9pt}
\noindent{\color{accent}\rule{\linewidth}{0.8pt}}
\begin{abstract}
We give a proof that a virtually polycyclic group has polynomial permutation stability exactly when it is virtually nilpotent. The same dichotomy holds for adaptive testing with access to generators and their inverses. On the negative side the query lower bound is exponential in the inverse distance, even with the size of the input given. The proof uses finite affine actions with short representatives for all translations and short generators for their common stabilizer. On the positive side we approximate local stabilizer distributions by small finite actions and compare two random partitions with polynomially many possible piece types. All repairs use the original set. The testing obstruction also applies to the solvable Baumslag--Solitar groups with expanding parameter.
\end{abstract}

\section{Statement and conventions}
Fix a finite presentation $G=\langle S\mid R\rangle$ and a tuple $\sigma\in\Sym(X)^S$ on a finite nonempty set. We use left actions and normalized Hamming distance $d_X$. Put
\[
 \delta_R(\sigma)=\sum_{w\in R} d_X(w(\sigma),\id),\qquad
 D_S(\sigma)=\min_{\tau:G\to\Sym(X)}\sum_{s\in S}d_X(\sigma_s,\tau(s)),
\]
where the minimum runs over homomorphisms. Write $\mathrm{SR}(\delta)$ for the supremum of $D_S$ with $\delta_R\le\delta$, over all $X$. Write $F_S(x)$ for Bradford's infimum of $(\sum_{w\in E}|w|)/\eta$ over finite sets $E$ of null words and $0<\eta\le1$ such that failure less than $\eta$ on every word implies distance less than $1/x$ on every generator to a single exact action \cite[Defs.~1.1--1.2]{Brad}. A tester knows $n=|X|$, can adaptively query $\sigma_s^{\pm1}(i)$ on $X=[n]$, and must distinguish $D_S=0$ from $D_S\ge\eps$ with probability at least $0.99$ on each promised input \cite[Def.~1.1]{BLM2}. Denote the optimal worst-case query bound over all sizes by $Q_S(\eps)$. All lower bounds also hold at success probability $2/3$.

\begin{thm}\label{main}
Let $G$ be virtually polycyclic. For every fixed finite presentation the following assertions hold, with constants depending on the presentation.
\begin{enumerate}[label=(\roman*)]
\item If $G$ is virtually nilpotent, there are $C,\alpha>0$ with
$\mathrm{SR}(\delta)\le C\delta^\alpha$. Both $F_S(x)$ and $Q_S(1/x)$ are polynomially bounded.
\item Otherwise, for some $c>0$, all sufficiently small $\delta>0$ and all sufficiently large $x$,
\[
 \mathrm{SR}(\delta)\ge\frac{c}{\log(1/\delta)},\qquad
 F_S(x)\ge \exp(cx),\qquad Q_S(1/x)\ge \exp(cx).
\]
The three lower bounds also hold for $\bs(1,q)=\langle a,t\mid tat^{-1}=a^q\rangle$ if $|q|\ge2$.
\end{enumerate}
\end{thm}

Qualitative stability of all these groups follows from Becker--Lubotzky--Thom \cite[Thm.~1.2]{BLT}. All virtually polycyclic groups are finitely presented. By Gromov's theorem \cite{Grom} the positive side includes every finitely generated group of polynomial growth. Thus the theorem addresses the question in \cite[\S6]{BM}, both parts of \cite[Question 5.2]{Brad}, Question 5.1 there and the first three existence questions in Question 5.4 there. It gives finite systems for both parts of \cite[Problem 2.16]{BLM1}. It does not establish arbitrarily large testing growth or handle the unstable groups of Question 5.3.

The puncture argument of \cite{BM} for free abelian groups motivates the lower bound. Blanchi \cite{Bla1,Bla2} studies fixed-relation rates for $\bs(1,q)$, including a claim of matching order. We use no estimate from those manuscripts. The extra issue for testing is that arbitrary null words may be chosen, or even arbitrary adaptive queries. Random relabelling is used in \cite[Prop.~7.2 and Lemma 7.16]{BLM1}. Here we randomize a modulus as well and count only the affine coincidences on an actual simulated transcript.

\section{Short words and the cost of deleting points}
We first give the lower bounds. The general ingredient is an action with several large regular orbits for a common subgroup. The subgroup need not act faithfully.

\begin{lem}\label{deletion}
Suppose a finite $G$-set $Y$ of size $N$ is a disjoint union of $k$ orbits $Y_i$ of a subgroup $D\le G$, each of size $b=N/k$. On $Y_i$, $D$ acts through the regular action of $D/K_i$. Assume that for each $i$ the subgroup $K_i$ is generated by at most $u$ elements of ambient word length at most $\ell$, and every class of $D/K_i$ has a representative of ambient length at most $\ell$. Here $k,u$ are fixed and $\ell\ge1$.
Delete a nonempty set $Z$ of $z$ points. On $X=Y\setminus Z$ skip the deleted entries in each generator cycle, obtaining $\sigma$. For every null word $w$,
\[
 d_X(w(\sigma),\id)\le |w|z/(N-z).
\]
If $b\ge 3$ and $\ell z/N$ is sufficiently small in terms of $k,u$, then every exact repair has maximum generator distance at least $c_{k,u}/\ell$.
\end{lem}
\begin{proof}
Until a path enters $Z$, the original and shortened paths agree, also for inverse edges. At each step at most $z$ original starting points go into $Z$. For a repaired action $\tau$ with maximum distance $e$, add $Z$ back as fixed points. The resulting action on $Y$ is at distance at most $\Delta=e+2z/N$ per generator from the original action. For a word of length at most $\ell$ disagreement on a uniform point of $Y_i$ has probability at most $k\ell\Delta$, by the triangle inequality on $Y$.
For each $i$, average over $y\in Y_i$ the sum of the indicator of $Z$, the number of disagreements on the chosen generators of $K_i$, and twice the fraction of disagreements on a chosen transversal. The expectation is at most
\[
 kz/N+(u+2)k\ell\Delta.
\]
If this is less than one, some $y_i\in X$ is fixed by $K_i$ in the repaired action and agrees with the original action on more than half the transversal. Its new $D$-orbit has size dividing $b$ and contains more than $b/2$ points of $Y_i$. Thus its size is $b$. Two such orbits cannot coincide since they contain strict majorities of disjoint sets of size $b$. They would occupy $N$ points of $X$, a contradiction. Choosing the two small constants gives the assertion.
\end{proof}

For the Baumslag--Solitar application we take $D=\langle a\rangle$, even though this subgroup need not be normal in $G$. For virtually polycyclic groups we next construct a suitable $D$ and the finite actions.

\section{Finite affine actions}

\begin{prop}\label{models}
For every group on the negative side of Theorem~\ref{main} there are fixed positive integers $k,d,B$, a subgroup $D$ and an action of $G$ on $k$ copies of $\Q^d$ by permutations of the copies and invertible affine maps between them, with coefficients in $\Z[1/B]$ for generators and inverses. For each sufficiently large $m$ coprime to $B$, reduction modulo $m$ gives an action on $k$ copies of $(\Z/m\Z)^d$ satisfying Lemma~\ref{deletion} with these copies as the $Y_i$, bounded $u$, and $\ell=O(\log m)$.
\end{prop}

For $\bs(1,q)$ take $k=d=1$, $B=|q|$, $a(x)=x+1$ and $t(x)=qx$. The common stabilizer in $D=\langle a\rangle$ is generated by $a^m$. All $a^j$ for $0\le j\le m$ have length $O(\log m)$ by expanding $j$ in base $|q|$, alternating the signs of the digits if $q<0$, and using nested conjugations by $t$. Replacing these generators by fixed words handles other finite generating sets.

\subsection{A simple rational quotient}
Let $G$ now be virtually polycyclic and not virtually nilpotent. By the classical structure theorem for polycyclic groups \cite[Thm.~15.1.6]{Rob} there is a finite-index normal subgroup $H$ with $D=H'$ nilpotent. Indeed we can take the normal core in $G$ of the finite-index subgroup supplied inside a polycyclic subgroup. The group $D$ is finitely generated. Conjugation on
$W=(D/[D,D])\otimes\Q$ factors through the abelian group $H/D$.

We claim that for some $t\in H$ the operator on $W$ has an eigenvalue of modulus greater than one. Otherwise all eigenvalues of each operator have modulus one, by invertibility and consideration of inverses. The operators preserve a full lattice. Their eigenvalues are roots of unity by Kronecker's theorem. The commuting operators can be simultaneously upper triangularized over $\mathbb C$. Passing to a finite-index subgroup containing $D$, using a common power of the finitely many generators of $H/D$, makes all diagonal characters trivial. On the rationalizations of
$D_j=\gamma_j(D)/\gamma_{j+1}(D)$, with $\gamma_j$ the lower central series, the same conclusion follows by the surjective equivariant multilinear commutator map from $W^{\otimes j}$. More explicitly, products of sufficiently many operators $h-1$ vanish on each rationalized layer. After another finite-index restriction containing $D$, the actions on the finite torsion subgroups of the $D_j$ are trivial. Hence one additional factor kills each integral layer as well. The derived group of this restricted subgroup lies in $D$, and iterated commutation thus descends through the finitely many layers to the identity. This would give a nilpotent subgroup of finite index.

There is a \emph{simple quotient} $V$ of $W$ on which such an expanding eigenvalue of $t$ still occurs. Indeed the image algebra of $\Q[H/D]$ in $\operatorname{End}_{\Q}(W)$ is finite-dimensional and commutative. Split it into local Artinian factors and take a component where the eigenvalue occurs. The maximal ideal is nilpotent, so the nonzero component modulo that ideal is nonzero. All simple factors in this component are isomorphic to the residue field, and the characteristic polynomial on the component is the product of those on a composition series. Projecting onto one residue-field line gives the desired quotient.

Identify $V$ with that number field $K$ on which $H$ acts by multiplication, denoted $\rho(h)$. Let $\pi:D\to V$ be the natural map, $L=\pi(D)$ its full lattice, $d=\dim_{\Q}V$ and $A=\rho(t)$. Since the multiplier of $t$ is different from one, $I-A$ is invertible. Define
\[
 c(h)=(I-A)^{-1}\pi(hth^{-1}t^{-1}).
\]
The identity $[gh,t]=g[h,t]g^{-1}[g,t]$ for $[g,t]=gtg^{-1}t^{-1}$ and commutativity of the linear parts imply $c(gh)=c(g)+\rho(g)c(h)$. Also $c(v)=\pi(v)$ for $v\in D$. This produces an affine action without any splitting assumption on the extension. In lattice coordinates all linear parts are integral unimodular and translation denominators divide $B=|\det(I-A)|$. Induce from $H$ to $G$ using fixed left coset representatives $g_i$, $1\le i\le k=[G:H]$. A generator $s$ carries copy $i$ to copy $j$ by the affine map of $g_j^{-1}sg_i$ when $sg_iH=g_jH$. Since $D$ is normal in $G$, its action on the $i$th copy is by translations with map $v\mapsto\pi(g_i^{-1}vg_i)$. This construction reduces modulo all $m$ coprime to $B$.

\subsection{Compressing a basis and a transversal}
It remains to control ambient word lengths, including when $A$ has eigenvalues on the unit circle. Use the real splitting of $K\otimes_{\Q}\R$ into $E_+,E_0,E_-$ according as the modulus of the corresponding embedding of the multiplier is greater than, equal to, or less than one. In the embedding norm, $A^{-1}$ contracts $E_+$, $A$ contracts $E_-$, and $A$ is isometric on $E_0$.

There is a unit $U$ preserving $L$ that strictly contracts every neutral embedding if there are any. To see this, the ring of multipliers preserving $L$ is an order in $K$. It contains $f\mathcal O_K$ for some positive integer $f$ by commensurability, and its units contain the kernel of reduction of $\mathcal O_K^\times$ modulo $f\mathcal O_K$ (for $f=1$ use all units). By Dirichlet's unit theorem the log vectors of this finite-index group form a full lattice in the weighted sum-zero hyperplane. The open cone with negative neutral coordinates in that hyperplane is nonempty because there is an expanding embedding. It contains a lattice vector. If $E_0=0$ take $U=1$.

For a fixed basis $e_1,\ldots,e_d$ of $L$ and $j=\ceil{C\log m}$ with $C$ large enough, the vectors
\[
 b_i=mU^j e_i
\]
form a basis of $mL$, have bounded neutral projection and have norm at most a fixed polynomial in $m$. The same bounds hold for representatives of $L/mL$ in the corresponding half-open parallelotope.

We show that every lattice vector $v$ with these bounds lifts under $\pi$ to an element of $D$ of ambient length $O(\log m)$. Choose $J=O(\log m)$ so that $A^{-J}v_+$ and $A^Jv_-$ have bounded norm. Starting at $z=A^{-J}v_+$, choose a lattice vector $u_J$ within the covering radius of $z$. Replace $z$ by $A(z-u_J)$ and repeat down to $u_0$. All choices are in a fixed finite set, since each new $z$ has bounded norm. Telescoping gives
\[
 v_+=\sum_{i=0}^J A^i u_i+O(1)
\]
in the whole real vector space. Apply the reverse construction with $A^{-1}$ to $v_-$. The combined residual in $L$ is bounded since $v_0$ is bounded. Each sum lifts with $O(J+1)$ letters by nested conjugation, using fixed lifts in $D$ of the bounded digits. This also handles the residual. In particular the argument never requires a power of $A$ to contract the neutral directions.

The preimage $\pi^{-1}(mL)$ is generated by lifts of the $b_i$ and a fixed finite generating set of $\ker\pi$, which exists because $H$ is polycyclic. The chosen representatives lift to a transversal. Conjugating by each fixed $g_i$ costs bounded additional length. This proves Proposition~\ref{models}.

\begin{cor}\label{cost}
The first two lower bounds in Theorem~\ref{main}(ii) hold.
\end{cor}
\begin{proof}
Delete one point in Proposition~\ref{models}. The maximum repair distance is at least $c_0/\log m$, while the sum of relator defects is at most $\sum_{w\in R}|w|/(km^d-1)$. Choosing $m$ coprime to $B$ of order $\delta^{-1/d}$ with a sufficiently large constant gives the first bound at every small $\delta$. For $F_S(x)$ choose such an $m$ of order $\exp(c_0x/2)$. For every admissible $(E,\eta)$ some $w\in E$ must fail on a fraction at least $\eta$, so $|w|/\eta\ge km^d-1$. This gives the second bound even for varying word sets. In this example adding back just one point permits repair with at most one changed image per generator on the old set.
\end{proof}

\section{Adaptive testing with the input size known}\label{adaptive}

A single puncture at a known modulus can reveal the modulus to the tester through the input size. We use two ensembles with the same public size. Fix an integer $M$ tending to infinity, set $P=M^{3/4}$ and $n=kM^d$. Choose a prime $p$ uniformly from $[P,2P]$. For large $M$, $p$ is coprime to $B$. Take $m_-$ and $m_+$, respectively, to be the nearest integers strictly below and strictly above $M$ satisfying
\[
 p\mid m_\pm,\qquad m_\pm\equiv 1\pmod B .
\]
They differ from $M$ by at most $2BP$. Define two distributions of inputs of size $n$.
\begin{itemize}
\item Complete the model of modulus $m_-$ to size $n$ with fixed points.
\item Shorten the model of modulus $m_+$ to size $n$ by deleting the excess points and skipping them in the cycles. Choose the deleted set independently of the later labelling, for example by a fixed ordering.
\end{itemize}
In both cases use a uniform bijection with $[n]$. The proportion added or lost is $O(P/M)$. The first input is exact. By Lemma~\ref{deletion} the second is at distance at least $c_1/\log M$ from every action since $(P/M)\log M=o(1)$.

\begin{lem}\label{coupling}
For a deterministic adaptive algorithm using at most $q$ queries, $1\le q\le M^{1/4}$, the two transcript laws are within
\[
 O\left(\frac{q^3}{P}+\frac{q^2}{n}+\frac{qP}{M}\right)
\]
in total variation, uniformly in the algorithm.
\end{lem}
\begin{proof}
Simulate both against the same ideal procedure. When a previously unseen numerical label is queried, open a fresh root with that label, choosing a uniform independent starting copy from $\{1,\ldots,k\}$. A vertex attached to a root is an endpoint copy and a rational affine map from the root's copy to it. Initially the map is the identity. Compose with the queried generator or inverse. Reuse the label if the result is the same map into the same copy at that root. Otherwise assign a uniformly chosen unused label. Different roots stay distinct. The rule is consistent because the arrows are invertible. There are at most $2q$ labels, all represented by paths of length at most $q$. The entire ideal record, including hidden starting copies, is independent of $p$.

For clarity, attach independent uniform points in the respective starting copies of the full model to all ideal roots, conditionally on the ideal record and the modulus. Evaluate the recorded paths from those points before any deletion. We list the exceptional events.
\begin{enumerate}[label=(\alph*)]
\item At a common root, two distinct rational maps with the same target copy might coincide at the chosen point. One entry of their difference, using augmented affine matrices, has a nonzero integer numerator of absolute value at most $\exp(Cq)$ after clearing denominators by a power of $B$. Indeed the list of generator arrows and inverse arrows is fixed and finite. At most $O(q/\log P)$ primes in the interval divide this integer. There are $\gg P/\log P$ primes in the interval by the prime number theorem. Unless the chosen prime is exceptional, equality forces a nontrivial affine equation modulo $p$ whose probability is at most $1/p$, since $p\mid m_\pm$. The total for all such pairs is $O(q^3/P)$.
\item Points from different roots might coincide. Given the record and modulus they are independent and uniform on their respective target copies, so this costs $O(q^2/n)$.
\item Any recorded endpoint, including each starting point, might lie in the deleted set. Uniformity on a copy bounds this by $O(qP/M)$ in total, since $k$ is fixed. Padding in the other distribution is encountered only when asking about a new label, with total probability $O(qP/M)$.
\end{enumerate}

Here is the deferred labelling justification. In the true exposure, the hidden vertex of any new queried label is uniform among unused vertices. Couple this choice to an independent draw from the full original model by rejecting already used or deleted vertices and resampling. For padding, first allow a padded draw with its correct probability, and on a nonpadded draw sample an unused original vertex. The independent proposal in the full model is exactly the uniform starting copy and point of the ideal procedure. A rejection of that proposal is covered by (b) or (c). A new endpoint of an exposed edge is assigned a uniform unused numerical label, coupled identically to the ideal choice. On a shortened cycle disagreement can first occur only when the original next vertex is deleted, also for inverse queries. Thus until the first exceptional event the histories coincide. One may continue the ideal record separately after a failure, so no conditioning on previous successful comparisons is used in the union bounds. The estimate follows for each law against the ideal law, and hence for the pair.
\end{proof}

Fixing the coins of a randomized tester and averaging preserves this upper bound. For $q\le c_2 M^{1/4}$ with $c_2>0$ sufficiently small the bound is strictly below $1/3$ for large $M$. Such a tester cannot have the required acceptance gap. Taking $M=\floor{\exp(c_1/(2\eps))}$ proves $Q_S(\eps)\ge\exp(c/\eps)$ after decreasing $c$. This completes the negative side. The lower bound concerns ordinary permutation queries, and does not grant an oracle for an arbitrary word at unit cost.

\section{Short subgroups in virtually nilpotent groups}\label{algebra}
For the remainder let $G$ be virtually nilpotent. Fix a torsion-free nilpotent normal subgroup $N$ of finite index, using the standard virtual torsion-freeness theorem and taking a core. Fix a central series of $N$ with infinite cyclic factors and a compatible Mal'cev basis $b_1,\ldots,b_h$. We use the classical facts on nilpotent groups in \cite{Seg,MMNV}. The coordinates of $b_1^{x_1}\cdots b_h^{x_h}$ are $(x_1,\ldots,x_h)$. In these coordinates the $i$th entry of multiplication is
\[
 x_i+y_i+P_i(x_{<i},y_{<i}),
\]
and that of the $a$th power is $ax_i+Q_i(a,x_{<i})$ for fixed rational polynomials. Each monomial in $P_i$ uses both inputs and the power polynomials vanish at $a=0$. Coordinates of a word of length $L$ in $N$ are polynomially bounded in $L$, by induction on the coordinates adding one letter at a time. Conversely the sum of the absolute coordinates bounds length in the basis. Word lengths on $N$ inherited from $G$ and internal to $N$ are comparable by Schreier rewriting.

In this proof $\poly(L)$ means a bound $C(1+L)^C$ for a constant depending only on the fixed group, generating set, presentation and auxiliary fixed choices. The constant can change at each occurrence. All compositions of such bounds below have a bounded number of stages.

\begin{lem}\label{short}
Suppose $H$ is generated by a subset $A$ of the word ball $B_G(L)$, $L\ge2$.
\begin{enumerate}[label=(\alph*)]
\item The number of possible $H$ is $\poly(L)$. Every element of $H\cap B_G(T)$ is a word of length $\poly(L+T)$ in $A^{\pm1}$.
\item Define the integer
\[
 \nu(H)=\operatorname{rank}_{\rm Hirsch}(H\cap N)+|HN/N|.
\]
It is monotone under inclusion and bounded by $h+[G:N]$. If $J\ge H$ and $\nu(J)=\nu(H)$ then $J$ is a union of cosets $jH$ with representatives of length $\poly(L)$, uniformly in $J$.
\item For every $T\ge1$ there is $K\triangleleft G$ with $[G:K]\le\poly(L+T)$ and
\[
 HK\cap B_G(T)=H\cap B_G(T).
\]
\end{enumerate}
\end{lem}
\begin{proof}
Put $H_0=H\cap N$. Representatives of $H/H_0$ can be taken of bounded $A$-length, so $H_0$ has Schreier generators of bounded $A$-length and ambient length $O(L)$. We record the triangular reduction for $H_0$.

Take the first coordinate $i$ not identically zero on the current generators. On their subgroup this coordinate is additive. If $M$ is the largest absolute entry there and $p$ the positive gcd, one can realize $p$ with $O(M+1)$ letters. In the cyclic group modulo $M$ reach $p$ with at most $M$ letters, then adjust by the generator of absolute entry $M$. Call the resulting pivot element $u$. Replace each generator $v$ by $vu^{-v_i/p}$. The kernel of the $i$th coordinate is generated by these new elements and their iterated commutators with $u$ up to the nilpotency class. Indeed the subgroup they generate is invariant under conjugation by $u$ and $u^{-1}$, by descending induction on commutator depth using $u w u^{-1}=[u,w]w$. The quotient is generated by $u$ and the coordinate distinguishes all its powers. Repeat inside the kernel.

There are at most $h$ stages. All new lengths in the initial generators, ambient lengths and coordinates stay polynomial in $L$. We obtain an ordered list $u_1,\ldots,u_s$ with increasing pivot indices $i_1,\ldots,i_s$ and positive entries $p_j$, such that every element of $H_0$ has a unique expression
\[
 f(a)=u_1^{a_1}\cdots u_s^{a_s},\qquad a\in\Z^s .
\]
Successive pivot division recovers the $a_j$, each polynomially bounded in $L+T$ for inputs of length $T$. The number of lists is polynomial by the coordinate bounds and the fixed maximum number of entries. Adding the bounded list of representatives of $H/H_0$ proves (a).

For (b), equality of $\nu$ gives equality of the finite images and of the Hirsch ranks. Thus $J=(J\cap N)H$. The pivot indices of $H_0$ are contained in those of $J_0=J\cap N$ because a pivot records a nonzero image on a central series layer. Their numbers equal the respective Hirsch ranks, so the indices coincide. The index $[J_0:H_0]$ is bounded by $\prod_j p_j$, by multiplying the indices on successive cyclic layers. Reduce an element of $J_0$ on the right by powers of the $u_j$ in order so its pivot entries lie in $[0,p_j)$. Write $v$ for this reduced representative. Some $1\le a\le[J_0:H_0]$ satisfies $v^a\in H_0$, by repetition of cosets. Its nonpivot entries are controlled as follows. Suppose the entries of $v$ before coordinate $i$ have polynomial size. The corresponding entries of $v^a$ then have polynomial size and determine all earlier pivot exponents in $f$ by triangular division. At a nonpivot coordinate $i$, these exponents determine $(v^a)_i$ as well. Comparing with $av_i+Q_i(a,v_{<i})$ bounds $v_i$ polynomially. At a pivot the bound already holds. Induction proves (b). Tracking the finite image is essential here since an arbitrarily distant reflection in the infinite dihedral group has rank zero.

For (c), first work in $N$. Fix an integer $D_0\ge1$ clearing denominators in multiplication and powering. The subgroup $N^{D_0^2 m}$ generated by the indicated powers has every coordinate divisible by $D_0 m$. Indeed each power has this property, as does its inverse, and the mixed terms in the product preserve it. Consequently an element of $H_0 N^{D_0^2m}$ is coordinatewise congruent modulo $m$ to some $f(a)$ with $a\in\Z^s$.

The polynomials of $f$ have bounded degree, coefficients polynomially bounded in $L$ and a common denominator $D_1$ bounded independently of $L$. This follows by at most $h$ compositions of the fixed formulas. The pivot equations have the form $x_{i_j}=p_j a_j+P'_j(a_{<j})$. Solve them formally in order, obtaining a rational polynomial map $b$ on the entire coordinate space with $b(f(a))=a$. Its degree is bounded and its coefficients and a common denominator $D_2$ have size $\poly(L)$, because there are boundedly many divisions by the $p_j$ and boundedly many polynomial operations. Set $m=D_2D_1 M$. If $x\equiv f(a)\pmod m$ coordinatewise, integer polynomial congruences first give
$b(x)\equiv a\pmod{D_1M}$, in particular $b(x)$ is integral. They next give $f(b(x))\equiv x\pmod M$. For inputs $x$ of length at most $T'$ the absolute discrepancies in the last comparison are at most $\poly(L+T')$, independently of $M$. Choose $M$ to be the least integer larger than this polynomial bound. Then equality holds, giving membership in $H_0$. Empty pivot lists are covered by the same argument with $f=1$ in group notation.

Finally $K=N^{D_0^2m}$ is characteristic in $N$, hence normal in $G$, of index in $N$ at most $(D_0^2m)^h$ by reducing Mal'cev exponents. For $x\in HK\cap B_G(T)$ cancel on the left the representative in $H$ of its finite image. This reduces to $H_0K$ at length $T'=O(T+L)$ in $N$. The preceding choice proves (c).
\end{proof}

\section{Approximating local laws by small finite actions}\label{local}

Give a permutation tuple its directed labelled graph, measuring distances in the underlying undirected graph. The rooted ball includes every labelled edge with both ends in it. Let $\mu_T(X)$ denote the law of the rooted $T$-ball at a uniform vertex. For $H\le G$ let $\mathcal B_T(H)$ be the rooted ball at $H$ in $G/H$ with its left action. The set $H\cap B_G(2T+1)$ determines this type by comparing endpoints and edges. In particular there are only $\poly(T)$ such types by Lemma~\ref{short}(a) applied to the subgroup generated by that intersection.

\begin{prop}\label{law}
For $T,r\ge2$ there is a polynomial bound $P(T+r)$ such that if $\delta_R(\sigma)\le1/P(T+r)$, the law $\mu_T(X)$ is within $O(1/r)$ in total variation of a convex combination of $\mu_T(Y)$ for finite transitive $G$-sets $Y$. The number of terms and the size of each $Y$ are bounded by $P(T+r)$.
\end{prop}

\begin{proof}
Fix for each $g\in G$ a shortest spelling $\widehat g$, with the empty spelling for the identity. For any $W$, outside a proportion $\poly(W)\delta_R$ of points $x$, every word of length at most $W$ has the same value at $x$ as the chosen spelling of its group element. Indeed impose
\[
 \sigma_s\widehat g(\sigma)x=\widehat{sg}(\sigma)x
 \quad (s\in S^{\pm1},\ |g|\le W)
\]
with $\sigma_{s^{-1}}=\sigma_s^{-1}$. There are polynomially many equations by polynomial growth. Each is a null word of length at most $2W+2$ and hence fails with probability at most $\poly(W)\delta_R$, using the polynomial Dehn bound for nilpotent groups \cite{GHR} and invariance up to equivalence under finite index and change of presentation. This last estimate follows by writing a null word as a product of conjugated relators and using bi-invariance. Induction from the right proves the assertion. Call such points good at $W$.

For all points define
\[
 A_L(x)=\{g\in B_G(L):\widehat g(\sigma)x=x\},\qquad
 H_L(x)=\langle A_L(x)\rangle .
\]
At a good point, for any required $L,U$, every element of $H_L(x)\cap B_G(U)$ has chosen spelling fixing $x$ provided $W$ is a sufficiently large polynomial in $L+U$. Indeed use Lemma~\ref{short}(a) to express it in the chosen generators, whose spellings and inverse spellings all fix $x$. In this proof we will require only a fixed number of polynomial scales and take one $W$ large enough for all of them.

\paragraph{A scale with no new short stabilizers.}
Suppose $L\le U$ and
\[
 \nu(H_L(x))=\nu(H_{L'}(x))
\]
where $L'$ is at least $U$ and at least the representative bound of Lemma~\ref{short}(b) for $L$. In the latter lemma take $H=H_L(x)$ and $J=H_{L'}(x)$. Every coset representative supplied there has length at most $L'$ and fixes $x$ in its chosen spelling, by the preceding paragraph applied at $L'$. If all representatives have length at most some $L_*\in[L,L']$, then $H_{L_*}(x)=H_{L'}(x)$. Thus we may obtain
\[
 H_{L_*}(x)=H_U(x) \qquad (L_*\le U\le L')
 \tag{1}
\]
by taking $L_*$ at least that representative bound. In particular, with $H=H_{L_*}(x)$, the actual short fixed elements through radius $U$ are exactly $H\cap B_G(U)$. The rooted graph at $x$ through radius $\floor{(U-1)/2}$ is then the corresponding ball in $G/H$. This follows by testing words $v^{-1}w$ and $v^{-1}sw$ at $x$.

\paragraph{Recurrence and normalizers.}
Fix a scale $L_*$ for the moment. The number of possible $H_{L_*}$ is at most $J_*=\poly(L_*)$ by Lemma~\ref{short}. Put $K_*=\ceil{rJ_*}$. For each $b_j$ of the fixed Mal'cev basis of $N$, consider the permutation $P_j=\widehat b_j(\sigma)$. Except on a proportion at most $1/r$ of points there is $1\le a_j\le K_*$ with
\[
 H_{L_*}(P_j^{a_j}x)=H_{L_*}(x).
\]
In fact for any one value of $H_{L_*}$ the subset of its points without a return within $K_*$ steps has disjoint translates under $P_j^a$ for $0\le a\le K_*$. Sum over the possible values.

If (1) holds with $U\ge L_*+2K_*\max_j |b_j|$ (use zero for the empty maximum), conjugating the fixing words at the return point gives $b_j^{-a_j} H b_j^{a_j}\le H$. This inclusion is equality. On intersecting with $N$ the two subgroups have identical images on every successive central series layer because conjugation by $N$ acts trivially there. Containment then gives equality by descending through the layers. Their images in $G/N$ agree as well. Consequently the normalizer contains all $b_j^{a_j}$. Its index in $G$ is at most
\[
 I_*=[G:N]K_*^h
\]
by the indices on the same cyclic layers. We have obtained a polynomial bound on the number of conjugates at this scale.

\paragraph{A finite model for such an $H$.}
Write $\mathcal C(H)$ for the conjugacy class. For $|\mathcal C(H)|\le I_*$ choose a representative $g$ of length at most $I_*$ for each class member $gHg^{-1}$, by walking in the finite conjugation graph. Apply Lemma~\ref{short}(c) with $L=L_*$ and radius $2T+1+2I_*$ to get $K$. Then for every $g\in G$,
\[
 \mathcal B_T(gHKg^{-1})=\mathcal B_T(gHg^{-1}).
\]
Indeed $K$ is normal and one may replace $g$ by the short representative of the same conjugate of $H$. The finite transitive action $Y_H=G/HK$ has polynomial size and its rooted law equals the law of $\mathcal B_T(H')$ for uniform $H'\in\mathcal C(H)$. To see both uniformities at once take a uniform element of the finite quotient by the intersection of $K$ and the kernel of the action on $\mathcal C(H)$.

\paragraph{Choice of scales.}
We give the order explicitly to avoid assuming that one scale works everywhere. Let $a=h+[G:N]+1$. Start with $L_1=T+r$. At step $i$ first take $L_{*,i}$ at least $L_i$ and the bound in Lemma~\ref{short}(b) for $L_i$. Compute $J_i,K_i,I_i$ as above at $L_{*,i}$. Choose a finite nonempty $F_i\subset B_G(V_i)$ with
\[
 \frac{|sF_i\mathbin{\triangle} F_i|}{|F_i|}\le (r I_i)^{-1}
 \qquad (s\in S^{\pm1}),
\]
where $V_i$ is polynomial in $r I_i$. One can take a ball. If the ratio $|B_G(v+1)|/|B_G(v)|$ exceeded $1+1/(2rI_i)$ throughout a sufficiently long interval starting at zero, polynomial growth would fail at its endpoint. An interval of length $C(rI_i)^2$ suffices after increasing $C$.

Choose increasing positive integers $M_i\ge r(V_i+1)$, then choose $L_{i+1}$ equal to
\[
 \max\{L_{*,i}+2K_i\max_j |b_j|,\ 2(M_i+V_i+T)+3,\ L_{*,i}+1\}.
\]
We always take polynomial choices. After $a$ steps all scales are polynomial in $T+r$. Select $W$ as the maximum of the finitely many required polynomial bounds, including the lengths of all displayed paths, and take the defect threshold making the proportion of points not good at $W$ at most $1/r$. At every good point there is some step $i$ with equal $\nu$ at $L_i,L_{i+1}$ by monotonicity and the bounded range. Let $E_i$ consist of such good points at step $i$ that also satisfy all the return conditions at that step. Then $|\bigcup_i E_i|/|X|\ge1-(1+ah)/r$. Each $x\in E_i$ has a model $G/H$ valid out to $M_i+V_i+T+1$ with at most $I_i$ conjugates. Here (1) is used with $U=L_{i+1}$.

\paragraph{Averaging the model laws.}
Define on the entire graph, with distance to the empty set infinite,
\[
 \alpha_i(x)=\max(0,1-d(x,E_i)/M_i),\qquad
 \lambda_i(x)=\alpha_i(x)\prod_{j>i}(1-\alpha_j(x)).
\]
The weights sum to at most one and to exactly one on the union. Since the $M_i$ increase, each $\lambda_i$ is $a/M_i$-Lipschitz. The measure obtained by averaging
$\sum_i\lambda_i(x)\delta_{\mathcal B_T(X,x)}$ over uniform $x$ loses $O(1/r)$ mass, where $\mathcal B_T(X,x)$ denotes its rooted ball. Replace each point mass in term $i$ by the average of the rooted balls at $\widehat g(\sigma)x$, $g\in F_i$. The resulting weighted measure differs in $\ell^1$ by at most $\sum_i aV_i/M_i=O(1/r)$, by changing variables separately for each permutation $\widehat g(\sigma)$.

Whenever $\lambda_i(x)>0$, choose a center in $E_i$ at distance less than $M_i$. In its chart $x$ is a vertex $vH$ and the balls just averaged have types $\mathcal B_T(gvHv^{-1}g^{-1})$. The label law on $\mathcal C(H)$ is within $O(1/r)$ of uniform. Indeed moving by a generator changes it in $\ell^1$ by at most $1/(r I_i)$. Sum the absolute differences over the edges of a spanning tree. Their sum is at most $2|S|/(rI_i)$ by summing the generator bounds over all labels. The range of masses is at most this sum, so their $\ell^1$ distance to uniform is at most $2|S|/r$. Pushing to types gives the law of $Y_H$ up to this error. Combining identical models and filling missing mass with a singleton proves the proposition. The count of possible centers' subgroups is at most $\sum_i J_i$.
\end{proof}

\section{From local statistics to a bijection}\label{matching}

An arbitrary cutting of a polynomial-size ball could give exponentially many piece types. We use separated centers so that each piece is specified by boundedly many competitors and their radii.

\begin{lem}\label{partition}
There exist $T=T(r)=O(r\log r)$ and $P_0(r)=\poly(r)$ as follows. Let $X$ be a permutation tuple graph and $Y$ a genuine finite $G$-set of the same size $n$. If $\|\mu_T(X)-\mu_T(Y)\|_{\TV}\le\theta$, there is a bijection under which the sum of normalized generator disagreements is at most
\[
 C\left(\theta+\frac1r\right)+\frac{P_0(r)}{\sqrt n}.
\]
\end{lem}
\begin{proof}
Take $r\ge2$ integral. Every Schreier graph of $G$ has uniformly doubling counting measure, including for nonnormal stabilizers. At a vertex with stabilizer $H$,
\[
 |B(2r)|\le \frac{|B_G(3r)|}{|H\cap B_G(r)|},\qquad
 |B(r)|\ge \frac{|B_G(\floor{r/2})|}{|H\cap B_G(r)|}.
\]
For the first inequality right multiply distinct representatives by $H\cap B_G(r)$. For the second, fibers on $B_G(\floor{r/2})$ have cardinality at most the denominator. Apply the two-sided polynomial volume bounds of Bass and Guivarc'h \cite{Bass,Gui}, also valid up to constants under finite index. In particular a ball of radius $Cr$ contains boundedly many centers at pairwise distance greater than $r$ for fixed $C$. Balls of radius $\floor{r/2}$ around them are disjoint, lie in a slightly larger ball and by doubling have volume comparable to it.

\paragraph{Partition rule.}
Use the same rule independently on both graphs. Start with no centers. In each of $J=\ceil{C_0\log r}$ independent rounds, mark each vertex $y$ independently with probability $1/(2|B(y,r)|)$. Add as centers those marked vertices with no other mark within distance $r$ and no previous center within distance $r$. Centers stay $r$-separated. Independently give each center a uniform integer radius in $[2r,3r]$ and an independent continuous uniform priority. Assign each vertex to the highest priority center covering it, making every uncovered vertex its own singleton. Each nonempty fiber is one piece, with its full induced directed labelled graph. Connectivity is unnecessary.

Set $L=(2J+30)r$ and $T=2L$. Call a vertex regular if its $T$-ball is a Schreier ball of $G$. All vertices of $Y$ are regular, and at most $\theta n$ of $X$ are irregular. At regular $x$, if no center is yet within $2r$, there is a probability bounded below by a fixed constant that exactly one mark occurs in $B(x,r)$ and no other mark occurs in $B(x,2r)$. Indeed for $y\in B(x,2r)$ the $r$-ball volumes are comparable to $|B(x,r)|$. The sum of marking probabilities on the inner ball is bounded below, that on the larger ball bounded above, and all probabilities are at most $1/2$. This event adds a center in $B(x,r)$. Hence for $C_0$ large, the chance $x$ is uncovered at the end is at most $1/r$. For a given incident edge only boundedly many centers within $3r+1$ could separate its ends by coverage, and each does so with conditional probability at most $1/(r+1)$ given the centers. Identical nonempty cover lists give the same assignment. Thus each such edge crosses pieces with probability $O(1/r)$.

\paragraph{Local complexity and concentration.}
Use independent randomness at the vertices for all rounds, radii and priorities. A vertex's piece type depends only on its labelled $L$-ball and randomness there. Center decisions through round $j$ depend on data within $(j+1)r$ of their location, including the ball sizes for marks. If $x$ is assigned to $z$, every member of that piece is within $6r$ of $x$ and all competing centers are within $9r$. The stated radius suffices also to determine internal edges.

Only $\poly(r)$ piece types can occur at regular vertices. The rooted $T$-ball has only $\poly(T)$ possibilities by Section~\ref{local}. There are boundedly many centers within $9r$ by separation and doubling. Listing their locations among polynomially many vertices, their radii and their relative priority order determines the piece at $x$, including the singleton alternative. No record of the rejected marks is needed.

For each unrooted piece type $A$ in this list count regular vertices whose piece has type $A$, and divide by $n$. Call this $Z_A$. The $\ell^1$ difference of the two vectors of expectations is at most $2\theta$, since output at regular vertices is a common subprobability kernel of the rooted ball. The regular status is deterministic. Given a regular $x$, there are at most $|B_G(T)|$ vertices with potentially overlapping randomness, since $T=2L$. All other output indicators are independent of the one at $x$. Consequently
\[
 \operatorname{Var}(Z_A)\le |B_G(T)|/n,\qquad
 \E\sum_A |Z_A-\E Z_A|\le \poly(r)/\sqrt n .
\]

Count now \emph{all} vertices by the type of their whole piece. Including irregular vertices adds at most $\theta$ in normalized $\ell^1$ mass, even for types outside the list. The expected $\ell^1$ difference of the full histograms is therefore $O(\theta)+\poly(r)/\sqrt n$. Pair up as many whole pieces of each type as possible using label-preserving graph isomorphisms. Equal-type pieces have equal size, so the unmatched fraction is half the histogram difference. Extend the bijection arbitrarily on those vertices. For each generator an image can disagree only at an unmatched vertex or across a cut edge of $X$. The expected normalized sum of cut edges is $O(1/r+\theta)$. Taking a realization at most the expected total cost proves the lemma.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{main}(i)]
Choose $T$ from Lemma~\ref{partition} at integer $r\ge2$ and apply Proposition~\ref{law}. For each term of weight $a_j$ and model size $n_j$ take $\floor{na_j/n_j}$ disjoint copies and complete to exactly $n$ points with fixed points. This increases total variation by at most $\sum_j n_j/n\le\poly(r)/n$. Lemma~\ref{partition} transports this action to $X$ with sum of errors $O(1/r)+\poly(r)/\sqrt n$.

If $\delta_R>0$, then $n\ge1/\delta_R$ since relation failures come in integer counts. Thus one fixed choice of constants $A,C$ ensures that $\delta_R\le 1/(Cr^A)$ suffices for the approximation proposition, rounding and a total error at most $C'/r$. The case $\delta_R=0$ needs no change. Taking $r$ of order $\delta_R^{-1/A}$ and increasing the constant for larger defects gives the power bound. The construction for small positive defect can use only polynomial-size orbits in $1/\delta_R$. Finally use $E=R$ and a sufficiently small inverse polynomial tolerance in $x$ for Bradford's cost. Testing each fixed relator on polynomially many random points gives the query upper bound by the probability of missing all failures. Empty relation sets are immediate.
\end{proof}

\section{Finite approximation of invariant random subgroups}
An invariant random subgroup is a conjugation-invariant probability measure on the space of subgroups. The qualitative relation between such measures and permutation stability is a central theme of \cite{BLT}. Proposition~\ref{law} also gives a uniform bound on the number of points needed for local approximation.

\begin{cor}\label{irs}
For each finitely generated virtually nilpotent group $G$ with a fixed word metric there is a polynomial $P$ with the following property. For every invariant random subgroup $H$, integer $T\ge 1$ and $0<\eta<1$, there is a nonempty finite $G$-set $Y$ of size at most $P(T+\eta^{-1})$ such that, for uniform $y\in Y$,
\[
 \left\|\operatorname{Law}(H\cap B_G(T))-
 \operatorname{Law}(\operatorname{Stab}_G(y)\cap B_G(T))\right\|_{\TV}\le\eta .
\]
This compares the joint membership pattern on the whole ball.
\end{cor}
\begin{proof}
All subgroups are finitely generated, so the space of subgroups is countable. The law is a countable mixture of uniform measures on finite conjugacy classes, since an infinite orbit cannot carry atoms of equal positive mass. For a single finite class choose one member $H_0$, some bound on its generator lengths, and the size of its conjugacy class. The finite model construction in Section~\ref{local} applied with these bounds realizes its rooted $T$-ball law exactly. These initial sizes need have no uniform bound. Truncating the mixture and approximating the finitely many weights by taking disjoint unions of copies yields a finite action $X$ whose rooted $T$-ball law approximates the desired one within $\eta/3$.

Apply Proposition~\ref{law} to this exact action, using radius $\max(2,T)$ and $r=\ceil{C/\eta}$ for a sufficiently large constant $C$. Restricting to radius $T$ if necessary, the new mixture is within another $\eta/3$ and has polynomially many terms of polynomial size, independently of $X$. For terms of sizes $n_j$ use the rounding construction of Section~\ref{matching} with any integer target size at least $3\sum_j n_j/\eta$, taking the least such integer. This costs at most $\eta/3$ in total variation. The membership pattern on $B_G(T)$ can be read by following the chosen words from the root, so passing to that pattern cannot increase the distance.
\end{proof}

\section{Examples and scope}
\paragraph{Two toral actions.}
For a concrete negative example take $\Z^2\rtimes_A\Z$ with
$A=\left(\begin{smallmatrix}2&1\\1&1\end{smallmatrix}\right)$. Its two translations and the linear map $A$ on $(\Z/m\Z)^2$ suffice directly. There is no neutral direction here. Both short generation of $m\Z^2$ and short access to the quotient enter Lemma~\ref{deletion}.

For an example with neutral directions, take $A$ to be the integral companion matrix of $X^4-X^3-X^2-X+1$. Writing $Y=A+A^{-1}$ gives $Y^2-Y-3I=0$. Its two scalar roots are $y_\pm=(1\pm\sqrt{13})/2$. The pair over $y_+>2$ is hyperbolic, while $-2<y_-<2$ gives a pair of eigenvalues on the unit circle. The unimodular matrix
\[
 U=I+Y,\qquad U^{-1}=Y-2I
\]
commutes with $A$ and contracts the neutral plane by $|1+y_-|<1$. Thus the change of basis used in Section~3 can be made explicit without invoking a general unit theorem for this example. At the other end of the dichotomy the integral Heisenberg group satisfies the power upper bound, with no freeness assumption on the approximate action.

\paragraph{Explicit exponents for a two-generator presentation.}
For $S=(a,t)$ of $\bs(1,q)$ let $b=|q|\ge2$ and $\gamma_b=\log b/(3(b+1))$. The proofs above give
\[
 \liminf_{x\to\infty}\frac{\log F_S(x)}{x}\ge \gamma_b,\qquad
 \liminf_{x\to\infty}\frac{\log Q_S(1/x)}{x}\ge \frac{\gamma_b}{4}.
\]
Indeed a string of $j$ base-$b$ digits uses at most $(b-1)j+2(j-1)$ letters, with signs adjusted for negative $q$. We can take $\ell=(b+1)(1+\floor{\log_b m})$ in Lemma~\ref{deletion}. Its expectation inequality with $k=u=1$ forces
\[
 e\ge (1-z/m)/(3\ell)-2z/m .
\]
For either a single deletion or the deletions of Section~\ref{adaptive} this is at least $(\gamma_b-o(1))/\log m$. Take the modulus for a single deletion, or the public size parameter $M$ for adaptive testing, of order $\exp((\gamma_b-\xi)x)$ for arbitrary fixed $0<\xi<\gamma_b$. For the single deletion stay coprime to $b$. Apply the argument of Corollary~\ref{cost} and Lemma~\ref{coupling}, respectively, and let $\xi$ decrease to zero. No optimality of these constants is claimed.

\paragraph{Limitations.}
The arguments give neither a sharp exponent for the nilpotent case nor matching upper bounds for the general exponential-growth case. In the testing construction the missing points themselves allow a flexible repair by restoring the full model and changing at most the number of deleted points per generator on the old domain. The proof gives no lower bound of comparable size for such flexible repairs.

\par\medskip\noindent AI tools used: ChatGPT
\end{document}